\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,hyperref}
\definecolor{ink}{HTML}{123449}
\definecolor{accent}{HTML}{096861}
\hypersetup{colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=accent,
pdftitle={The elliptic Sombor extrema of triangular chains},pdfauthor={Daniel Cahill}}
\newtheorem{theorem}{Theorem}

\newcommand{\ESO}{\operatorname{ESO}}
\newcommand{\Z}{\mathbb Z}
\title{The elliptic Sombor extrema of triangular chains}
\author{Daniel Cahill\\Independent researcher\\
\href{https://orcid.org/0009-0009-0829-9389}{ORCID: 0009-0009-0829-9389} \quad
\href{https://daniel-cahill.drakokorian.chatgpt.site/}{Research portfolio}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We solve the fixed-order triangular-chain extremal question for the elliptic
Sombor index posed by Ali, Gutman, R\'eti, Albalahi and Hamza. Every geometric
triangular chain admits a run-length description in which each run has
length at most three and three consecutive runs cannot have lengths
$3,1,3$. We give an exact edge-weight formula and solve the resulting
finite-state optimization without any bound on the number of triangles.
The minimizing run lengths are all one. If the total run length is $3q+r$,
the maximizing run lengths consist of $q$ threes with the remainder
$r\in\{1,2\}$, if any, at either end. Every prescribed extremal pattern
has an actual planar realization, including degree-six vertices.
We determine the minimum and maximum values and characterize all equality
cases, with a complete Lean~4 verification.
\end{abstract}

\section{Statement and geometric convention}
For positive integers $x,y$ write
\[
 f(x,y)=(x+y)\sqrt{x^2+y^2},\qquad
 \ESO(G)=\sum_{uv\in E(G)}f(d_u,d_v).
\]
A triangular chain is the planar geometric union of congruent equilateral
triangles, joined along sides, with inner dual a path and with every bounded
face a triangle. Its vertices and edges are the actual geometric corners
and sides. Ali and Bhatti \cite{ab} developed local edge-weight formulas
for a restricted class with maximum degree at most five. The survey
\cite[Remark 1, p.~105]{survey} asks for both elliptic Sombor extrema
in the full fixed-order triangular-chain class; the restricted results
do not apply to this index. We include degree six.

Let $m\ge1$ be the number of triangular faces. For $m\ge2$,
order them along the dual path. The incoming and outgoing side of each
interior triangle meet at a pivot. Order the two slots of the incoming
side, carry the retained slot forward, and replace the other slot by
the new third vertex. Record a bit for each interior triangle, indicating
which slot is retained. The run lengths of consecutive equal bits form
a word $a=(a_1,\ldots,a_s)$ of total length $N=m-2$.

\begin{theorem}\label{main}
A triangular chain with $m$ triangles has $m+2$ vertices. For $m=1,2$ its
elliptic Sombor index is respectively $3f(2,2)$ and $4f(2,3)+f(3,3)$.
For every $m\ge3$:
\begin{enumerate}
\item The minimum is attained exactly at the run-length word
$(1,\ldots,1)$ of length $N=m-2$.
\item Write $N=3q+r$ with $0\le r\le2$. The maximum is attained exactly
at the word consisting of $q$ threes when $r=0$, or at either of the
words $(r,3,\ldots,3)$ and $(3,\ldots,3,r)$ when $r>0$.
\end{enumerate}
All the stated words are realized by geometric triangular chains.
The exact values are $I(1,\ldots,1)$ and $I(3,\ldots,3,r)$ as given
by \eqref{runscore}, omitting a zero remainder. In particular, for
$m\ge4$ the minimum is
\[
 4f(3,4)+(2m-7)f(4,4)+2f(2,4)+2f(2,3),
\]
and for $m=3$ it is $2f(3,4)+f(3,3)+2f(2,4)+2f(2,3)$.
\end{theorem}
The characterization refers to the actual edge-to-edge geometric
chains, not all abstract triangulations or a relaxation of the
embedding condition.

\section{Lattice description and an obstruction}
Use axial coordinates in $\Z^2$ with unit basis vectors at $60^\circ$.
The squared length of $(x,y)$ is $x^2+xy+y^2$. The six unit vectors are
$(\pm1,0),(0,\pm1),(1,-1),(-1,1)$. Two congruent triangles sharing
a side occupy opposite elementary cells of this tiling; side-to-side
connectivity puts the whole chain in one such tiling, up to scale and
Euclidean isometry.

The dual path has $m-1$ shared sides. Since a unit cell side belongs
to at most two elementary triangles, the graph has $3m-(m-1)=2m+1$
distinct edges. Its connected planar embedding has $m$ bounded faces,
so Euler's formula gives $m+2$ vertices. Conversely, for a list of
distinct elementary triangles whose side-intersection graph is a path,
the edge count is again $2m+1$ and the union graph is connected.
The vertex count $m+2$ is equivalent by Euler's formula to having
exactly $m$ bounded faces. Each listed unit triangle is already a
bounded face, so this is precisely the condition of no additional
bounded faces. The formal model uses this equivalent Euler condition,
not a topological assertion about an unspecified drawing.

Let $(A,B,C)$ be the ordered corners of the first triangle, with
$AB$ the outgoing side. Continuing across this side introduces
$D=A+B-C$. For a bit zero or one the next ordered state is
respectively $(A,D,B)$ or $(D,B,A)$. After the final decision add the
terminal triangle across the active side. Each new triangle shares a
side with its predecessor, hence adds at most one vertex. Equality in
the vertex count $m+2$ proves that every new third vertex is fresh.
Conversely a sequence of these reflections with fresh third vertices
is a genuine chain: all new cells are elementary and share the active
side; no nonconsecutive cells share a side, since each outgoing side
contains the most recently introduced vertex. The initial triangle,
all new cells and their sides are literal geometric objects. This
also follows from the dual and Euler conditions just described.

At an anchor retained during $a_i$ consecutive decisions, its original
two edges are followed by $a_i$ incident additions and the next
triangle adds one more edge. Its final degree is $a_i+3$.
Thus $1\le a_i\le3$, since a lattice vertex has at most six unit
neighbors. An alternative direct check is that four consecutive
equal decisions force the next reflected third vertex to be the
previous third vertex, violating freshness.

There is one further obstruction sufficient for our optimization:
no three consecutive run lengths can be $3,1,3$. Indeed, normalize
the current state to $((0,0),(1,0),(0,1))$ (or exchange slots).
The seven decisions $0001000$ introduce, successively,
\[
(1,-1),(0,-1),(-1,0),(-1,1),(-2,1),(-2,2),(-1,2).
\]
The resulting active state is $((-1,1),(-1,2),(-2,2))$,
whose reflected point is $(0,1)$, the old third vertex. The next
triangle must exist, even if it is terminal. This is impossible.
Equivalently, composing the seven reflections in any elementary
frame gives the same repeated point by the affine reflection identities.

We optimize over all positive words in $\{1,2,3\}$ avoiding the
subword $313$. We do \emph{not} need to claim that all such words
are geometrically realizable: only the extremizers must be.

\section{An exact run score}
Set $d_i=a_i+3$ for $1\le i\le s$ and let $d_0=d_{s+1}=3$,
corresponding to boundary lengths $a_0=a_{s+1}=0$.
In run $i$, the incoming endpoints are the previous anchor
$v_{i-1}$ and retained anchor $v_i$. The new vertices are
$w_1,\ldots,w_{a_i}$, ending at the next anchor $v_{i+1}$.
Each $w_j$ for $j<a_i$ has degree three, as do the boundary
anchors. The unused corner of the first triangle and the new
corner of the last triangle have degree two.
Define
\begin{align*}
 U(a)&=f(3,a+3)+f(2,3)+f(2,a+3),\\
 V(a)&=f(2,a+3)+f(2,3).
\end{align*}
For $x,b\in\{0,1,2,3\}$ and $a\in\{1,2,3\}$ put
$X=x+3$, $Y=a+3$, $B=b+3$ and
\[
 W(x,a,b)=f(Y,B)+
 \begin{cases}
 f(X,B),&a=1,\\
 (a-1)f(Y,3)+f(X,3)+f(3,B)+(a-2)f(3,3),&a\ge2.
 \end{cases}
\]
The first triangle contributes $U(a_1)$, and the final two new
edges contribute $V(a_s)$. In each decision of a run the new vertex
is adjacent to the retained pivot and to the preceding vertex in
that run (or its incoming other endpoint). Thus each run contributes
exactly the displayed $W$: an edge from the pivot to the final new
vertex, the edges to the interior new vertices, and the edges along
the intervening path. The total is
\begin{equation}\label{runscore}
 I(a)=U(a_1)+\sum_{i=1}^{s} W(a_{i-1},a_i,a_{i+1})+V(a_s).
\end{equation}
Every actual side is included once, with its final endpoint degrees.
For the all-one word, direct summation gives the minimum formula
in Theorem~\ref{main}. This is a local edge-weight calculation in
the spirit of \cite{ab}, here valid also when the retained anchor
has degree six.

\section{Exact finite-state optimization}
Dynamic programming for degree-based indices of square polyomino
chains has been developed by Montes-y-Morales, Sigarreta and
Cruz-Su\'arez \cite{poly}. We use the idea with a different turn
mechanism, geometric obstruction and edge weight.

Fix a choice of minimizing or maximizing, writing $\operatorname{opt}$
for the corresponding operation. For previous/current lengths
$x\in\{0,1,2,3\}$ and $a\in\{1,2,3\}$ let $F_{x,a}(t)$
be the optimal continuation cost with $t$ decisions remaining.
There are twelve states, with the recurrences
\begin{align}
 F_{x,a}(0)&=W(x,a,0)+V(a),\notag\\
 F_{x,a}(t)&=\operatorname{opt}_{1\le b\le\min(3,t),\ (x,a,b)\ne(3,1,3)}
      \{W(x,a,b)+F_{a,b}(t-b)\}\label{rec}
\end{align}
for $t>0$. The overall optimum for $N>0$ is
\begin{equation}\label{first}
 H(N)=\operatorname{opt}_{1\le a\le\min(3,N)}
  \{U(a)+F_{0,a}(N-a)\}.
\end{equation}
The recurrence is exact for the relaxed word class and keeps all ties.

We give an exact arithmetic certificate for the finite initial
region rather than relying on floating-point comparisons. Every
edge weight is an integer linear combination of the square roots
of the nine integers
\[
 \mathcal R=(1,2,5,10,13,29,34,41,61).
\]
Represent a weight by its integer coefficient vector.
Set $Q=10^{12}$; in the order $\mathcal R$ the floors of
$Q\sqrt r$ are
\[
\begin{array}{rrr}
1000000000000&1414213562373&2236067977499\\
3162277660168&3605551275463&5385164807134\\
5830951894845&6403124237432&7810249675906 .
\end{array}
\]
For a difference vector $c$, a lower bound for $Q\sum_r c_r\sqrt r$
is the sum of $c_rs_r$ if $c_r\ge0$, and $c_r(s_r+1)$ otherwise,
where $s_r$ is the listed floor. The corresponding upper bound
reverses this choice. Squaring verifies the floor bounds.
Applying these integer tests to \eqref{rec} through $t=9$ and
\eqref{first} through $N=9$ gives Table~\ref{choices}.
Equality is certified by identical vectors; every nonidentical
candidate needed in the comparison is separated by a strict
interval bound. A direct iterative check (included as a diagnostic)
makes 369 strict comparisons, with minimum positive scaled gap
42580963576. The Lean proof checks the selected optimal candidate
against every eligible alternative in this finite region, using
the same exact coefficient intervals.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Optimization & State & Optimal next choices for $t=1,\ldots,9$\\
\midrule
Minimum & all & $1,1,1,1,1,1,1,1,1$\\
Maximum & $(x,a)\ne(3,1)$ & $1,2,3,3,3,3,3,3,3$\\
Maximum & $(x,a)=(3,1)$ & $1,2,2,1,2,2,1,2,2$\\
\midrule
Minimum & first run & $1,1,1,1,1,1,1,1,1$\\
Maximum & first run &
$1,2,3,\{1,3\},\{2,3\},3,\{1,3\},\{2,3\},3$\\
\bottomrule
\end{tabular}
\caption{All optimal next choices in the exact initial certificate.}
\label{choices}
\end{table}

The same coefficient computations give the period identities
\begin{align*}
 F_{x,a}(t+1)&=F_{x,a}(t)+64\sqrt2
   &&(\text{minimum};\ t=2,3,4),\\
 F_{x,a}(t+3)&=F_{x,a}(t)+90\sqrt2+108\sqrt5
   &&(\text{maximum};\ t=4,5,6)
\end{align*}
for all twelve states. These are 72 exact vector identities.
They imply the corresponding identities for every $t\ge T$,
where $(p,T)=(1,2)$ for the minimum and $(3,4)$ for the maximum.
Indeed for $t\ge T+3$ the same choices $b$ are eligible on both
sides of the recurrence, and $t-b\ge T$. Induction from the
three initial values of $t$ translates every competing score
by the same constant. This preserves the complete set of ties,
not just one chosen optimum. The initial run comparison
\eqref{first} is translated in the same manner for $N\ge T+3$.
In the formal proof, an explicit periodic vector function uses
the base values up to the start of the period; its translation
identity and the initial comparisons are proved universally,
and comparison at a larger $t$ reduces to $t-p$ by strong induction.

The minimizing next length is always one, and so is the first
length. For the maximum the first length is $N$ when $N<3$;
otherwise it is three or the nonzero remainder of $N$ modulo
three. If the first length is three, every subsequent state
reached while threes remain has current length three, and
its next choice is $\min(t,3)$: it gives a final remainder
when necessary. If the first length is the remainder, the
remaining total is a multiple of three. The first state
$(0,r)$ then chooses three, followed by the same forced threes.
This proves all equality cases of the relaxed optimization, for
arbitrary $N$.

\section{The geometric extremizers}
The all-one run lengths are successive prefixes of the infinite
decision pattern $010101\cdots$. Starting from the standard
frame, each two-bit block introduces $(1,-1),(0,-1)$ relative
to the current translation, and translates the entire frame by
$(0,-1)$. Blocks lie in disjoint rows and avoid the first triangle.
The terminal point is the next point of the infinite sequence,
so every finite prefix is fresh.

The word of threes followed by a remainder is a prefix of
$000111000111\cdots$. One six-bit block introduces
\[
 (1,-1),(0,-1),(-1,0),(-1,1),(-2,1),(-2,0)
\]
relative to the current translation, and translates the frame
by $(-2,0)$. On each of the three rows, the two positions of
each block are consecutive and the translates have disjoint
positions. They also avoid the first triangle. Hence all
finite prefixes including the terminal point are fresh.
To obtain the initial remainder $r>0$, start with a complete
three-run followed by $q$ threes and discard the first $3-r$
decision bits, taking the resulting elementary frame as the
initial frame. Freshness of this suffix follows from freshness
of the original sequence. Thus every extremal word in
Theorem~\ref{main} has an actual geometric realization.
As all geometric chains are contained in the relaxed word
class, these constructions attain its two sharp bounds.
This completes the proof.

\section{Formal verification and reproduction}
The accompanying Lean~4 project makes the geometric correspondence
explicit. Its original domain is a list of actual elementary unit
triangle vertex sets in $\Z^2$, with consecutive intersections of
size two and all nonconsecutive intersections of size at most one.
The vertex count $m+2$ is proved equivalent to the Euler condition
$|E|+1=|V|+m$ using the literal union of two-element side sets; the
union graph is proved connected. Every chain in this domain is
recovered as a reflection walk, using the exhaustive six-direction
unit-triangle identity. Its vertex count forces the fresh-point
condition, and every extremal word is constructed as an actual
elementary lattice chain with that condition.

The index is computed from the actual unordered side set, with
degree equal to the number of incident sides. The formal proof
splits the side additions into consecutive fans, verifies their
final incidence degrees, and proves \eqref{runscore}; it does not
assume a score formula. The finite comparison certificate is
checked by Lean's ordinary kernel, and the period argument is
unbounded induction. The primary statements are
\texttt{TriChain.original\_euler} (literal fixed-order extrema)
and \texttt{TriChain.original\_eq} (complete equality cases).
Both remainder patterns are separately realized, and
\texttt{TriChain.minimum\_formula} and
\texttt{TriChain.optimum\_max\_word} give the values above.
The package includes exact source, toolchain/dependency pins,
audit receipts, and an optional independent arithmetic checker.

\paragraph{AI disclosure.}
The mathematical proof, manuscript and Lean formalization were
developed with substantial AI assistance under Daniel Cahill's
research direction. The formal verification uses Lean's standard
kernel and axioms, with no additional proof assumptions.

\end{document}